\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 

\usepackage{lmodern}

\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.83in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Area Is Not a Steklov Spectral Invariant for Strictly Convex Plane Domains},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Area Is Not a Steklov Spectral Invariant for Strictly Convex
Plane Domains}
\author{}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that the ordinary Steklov spectrum does not determine the area
of a simply connected, strictly convex plane domain with real-analytic
boundary. The original Hu-\/-Shi-\/-Tang degree-seven pairs exhibit a
nonzero signed area law, with an explicit relative error below 0.2
percent on a specified parameter range. For nearby branch values we
determine the entire equal-area locus. Within the degree-seven family we
also determine the optimal exponent and sharp asymptotic constant in
terms of the small mean isoperimetric deficit.
\end{abstract}

\section{Results}\label{results}

Let \(D\) be the unit disk, \(T=\partial D\), and \(dA\) ordinary planar
area. A degree-seven proper holomorphic disk map \(B\) has \textbf{type
\((u,v)\)} here if its two branch values are \(u\ne v\) and its local
degrees above them are respectively \((2,2,1,1,1)\) and \((3,3,1)\). For
each type there are two covers up to holomorphic source automorphisms.
Take the zero-free holomorphic derivative with boundary modulus
\(|B'|/7\), normalized to be positive at zero, and integrate from zero.
The image of the disk, whenever the primitive embeds the closed disk, is
the corresponding domain. The derivative is required to extend
holomorphically and without zeros across \(T\). Denote the two areas by
\(A_+,A_-\), using the labels specified below. Set \[
K=\frac{7\sqrt7}{1440}.
\]

\textbf{Theorem A.} The two domains have perimeter \(2\pi\) and the same
ordinary Steklov spectrum with multiplicities. For \(u,v\) sufficiently
small they exist, are strictly convex with positive curvature and have
real analytic boundaries. Uniformly as \(u,v\to0\), \[
\frac{A_+-A_-}{\pi}
=\operatorname{Im}(\overline u v)
\left[K+O\!\left(|u|^2+|v-u|^{4/7}\right)\right]. \tag{1}
\] The factorization holds even on the collinear locus. More generally,
if the pseudohyperbolic distance \(b=|(v-u)/(1-\overline u v)|\) is
sufficiently small, then for \textbf{every} such pair of embeddings the
sign of the area difference is the sign of
\(\operatorname{Im}(\overline u v)\). In particular, the real
normalization \(0,b\) always gives equal areas whenever the domains
exist.

For the actual branch values \(u=\epsilon\), \(v=(2+i)\epsilon\) in
{[}HST, §3.2, (2){]}, after their final perimeter normalization, no
extra deformation is needed. The original unordered pair satisfies \[
\big|\,|\Omega_{P,\epsilon}|-|\Omega_{L,\epsilon}|\,\big|
=\pi K\epsilon^2\big(1+O(\epsilon^{4/7})\big). \tag{2}
\] Section 8 gives a finite arithmetic certificate for relative error
below \(0.2\%\) throughout \(0<\epsilon\le10^{-7}\). The proofs of (1),
(2) and Theorem B below require no computer-assisted inequalities.

\textbf{Theorem B.} Put \(\mathcal D=1-(A_++A_-)/(2\pi)\). Over this
entire family of embedded pairs the optimal power of the small mean
isoperimetric deficit is \(9/4\). More precisely, with \(c_2\) from §3,
put \[
C_*=\frac{8|c_2|^2}{147},\qquad
\lambda_*=\sqrt{4C_*/21}.
\] Then \[
\limsup_{\mathcal D\to0}
\frac{|A_+-A_-|}{\pi \mathcal D^{9/4}}
=\frac{K\lambda_*}{(C_*+3\lambda_*^2/2)^{9/4}}. \tag{3}
\] The limit superior is attained along an explicit family of strictly
convex pairs converging smoothly to the disk. The exponent and constant
in (3) concern only this two-branch-value construction.

\textbf{Comparison.} {[}HST{]} proves noncongruence and isospectrality.
An argument by mixed moments and polarization gives an almost-everywhere
area distinction under a two-real-parameter deformation. The calculation
here finds the entire exceptional locus for close branch values,
separates the original {[}HST{]} examples, and optimizes the separation
under an intrinsic geometric normalization. No claim of a continuous
deformation at one fixed spectrum is made.

\section{The covers, labels and
spectrum}\label{the-covers-labels-and-spectrum}

For a finite Blaschke product \(B\) of degree seven let \(O_B\) be the
zero-free function with boundary modulus \(|B'|/7\) and \(O_B(0)>0\). It
exists by dividing \(B'/7\) by the finite Blaschke product of its
critical points, then correcting the phase. The quotient is regular and
nonvanishing across \(T\) because \(zB'/B\) is positive there, being a
sum of Poisson kernels. The maximum principle for the ratio and its
inverse gives uniqueness. Precomposition of \(B\) by a source
automorphism only precomposes the primitive and changes it by a
Euclidean rotation and translation, as is seen by comparing the moduli
of the derivatives. A rotation of the target of \(B\) leaves \(O_B\)
unchanged.

To classify the covers, choose two simple meridians generating the
fundamental group of the punctured disk. Make a bipartite graph with the
cycles of their two permutations as vertices and with each sheet an edge
joining its two cycles. Transitivity makes it connected. It has eight
vertices and seven edges and hence is a tree. Cyclic orders around the
vertices recover the permutations up to simultaneous relabeling. The two
vertices of degree two on the first side join the three vertices on the
second side into a path. The second-side leaf is an endpoint. The
central vertex has three distinguishable incident branches, one going to
the second-side leaf, one to the other trivalent vertex, and one to a
first-side leaf. It has two cyclic orders. The other trivalent vertex
has two interchangeable leaf branches. Thus there are precisely two
possible permutation pairs. For branch values \(0,b\) real, choose the
base point between them and symmetric meridians. Conjugation reverses
both cycles and exchanges the two classes. Matching monodromy gives
equivalence of disk covers by continuation of the matched inverse
branches and removability at the omitted points.

Both classes occur in the actions on the seven nonzero vectors and seven
nonzero linear forms of \(\mathbb F_2^3\). Take \(x=I+E_{12}\) and \(y\)
cycling the three basis vectors, acting contragrediently on forms. Their
fixed point counts give the indicated cycle types. Conjugating \(x\) by
powers of \(y\) and taking commutators gives all elementary row
additions, generating \(\operatorname{GL}_3(\mathbb F_2)\). These
transitive actions are inequivalent since the stabilizer of the first
coordinate form, consisting of matrices with first row \((1,0,0)\),
fixes no common nonzero vector. The incidence matrix
\(N_{\ell,p}=\mathbf1_{\ell(p)=0}\) intertwines them and is invertible
because \(NN^{\mathsf T}=2I+\mathbf1\mathbf1^{\mathsf T}\). Existence as
disk covers also follows directly from the polynomials below for small
\(b\). For general \(b\) one can cut and glue the seven sheets and fill
each length-\(m\) cycle in a power chart of degree \(m\). The resulting
connected orientable surface with boundary has Euler characteristic
\(7-6=1\), so it is a disk. Uniformization gives a proper disk map. Such
a map is a finite Blaschke product by dividing by the factors of its
zeros and using properness and the maximum principle.

For real branch values \(0,b\) label the cover arising from the
polynomial in §3 by plus and take its reflected conjugate as minus. The
restriction of that polynomial to the preimage of the disk gives a disk
cover for every \(0<b<1\). Indeed the plane monodromy is transitive and
both finite branch values lie in the disk, so the restricted monodromy
is still transitive. The same Euler characteristic computation applies.
For general ordered values set \[
\phi_a(w)=\frac{w-a}{1-\overline a w},\quad
\xi=\frac{\phi_u(v)}b,\quad a=-\overline\xi u .
\] The map \(w\mapsto\xi\phi_a(w)\) sends \(0,b\) to \(u,v\) and defines
the labels by postcomposition. In these coordinates the area functions,
defined even with multiplicity, are \[
A_\pm(b,a)=\int_D |O_{B_\pm}(z)|^2|\phi_a'(B_\pm(z))|^2\,dA(z). \tag{4}
\] Indeed the primitive derivative is \(O_{B_\pm}\phi_a'(B_\pm)\) up to
phase. Reflection gives \(A_-(b,a)=A_+(b,\overline a)\).

Here is the spectral argument for completeness. The derivative modulus
in (4) on \(T\) is \(|B_\pm'|\,r(B_\pm)\) with \(r=|\phi_a'|/7\). Its
integral is \(2\pi\) by the boundary winding number. The ordinary
Steklov equations on the images pull back to harmonicity on \(D\) and
\(\partial_\nu f=\sigma |B_\pm'|\,r(B_\pm) f\) on \(T\). List the values
of any eigenfunction of the first problem on the local inverse branches
over a regular target point. Multiply the column by \(N\) or \(N^{-1}\)
in the appropriate direction. Intertwining makes the resulting function
on the second source independent of continuation path. It is harmonic
away from the exceptional fibers and bounded there, hence extends
harmonically. On a boundary arc an inverse branch scales the normal
derivative by \(1/|B_\pm'|\), leaving the same equation
\(\partial_\nu f=\sigma r f\) on each target component. Multiplication
by the constant matrix preserves this equation. Its inverse reverses the
construction, proving equality with multiplicities.

\section{An explicit polynomial
model}\label{an-explicit-polynomial-model}

Take \[
\alpha=\frac{7+i\sqrt7}{4},\qquad
P(X)=(X^2-1)^3(X-\alpha),\qquad
c=\frac{27(87\alpha+7)}{2401}.
\] The derivative is \((X^2-1)^2(7X^2-6\alpha X-1)\). The remainder of
\(P\) upon division by the quadratic is \(c\), using
\(2\alpha^2-7\alpha+7=0\). The quadratic has distinct roots different
from \(\pm1\). Thus \(1-P/c\) has the required local degrees at \(0,1\).
Put \[
P(X+\alpha/7)-c=\sum_{j=0}^7 C_j X^{7-j},\qquad
\gamma^7=-c,\qquad
C(q)=\sum_{j=0}^7 c_j q^j,\qquad c_j=C_j/\gamma^j.
\] We have \(C_0=1\), \(C_1=0\), \(C_2=-3(\alpha+1)/2\), and direct
expansion gives \(|c_j|<6\) for \(2\le j\le7\). For \(t>0\) let
\(b=t^7\). The monic polynomial \[
p_t(z)=z^7 C(t/z)
=t^7\left(1-P(\gamma z/t+\alpha/7)/c\right)
\] has branch values \(0,b\). Changing the seventh root only rotates the
source. The minus polynomial is obtained by conjugating its
coefficients. We next construct the disk maps for small \(t\) and
control their dependence on \(t\).

\section{Analytic uniformization in two independent
variables}\label{analytic-uniformization-in-two-independent-variables}

For Laurent series on the circle use the norm
\(\|f\|_\rho=\sum_{j\in\mathbb Z}|f_j|\rho^{|j|}\), \(\rho\ge1\). This
is a Banach algebra norm. Write \(P_+,P_-\) for the projections onto
positive and negative frequencies, each retaining half the constant.
They have norm at most one and sum to the identity. Let \(C^*\) have
conjugate coefficients. With independent parameters \(t,s\) solve \[
\begin{aligned}
T_+&=\log C(tz^{-1}e^{-h}),\qquad
T_-=\log C^*(sz e^{-g}),\\
h&=-P_+(T_++T_-)/7,\qquad
g=-P_-(T_++T_-)/7. 
\end{aligned} \tag{5}
\] All logarithms are expanded at one. For \(|t|,|s|\le1/20\) take
\(\rho=2\) and the ball \(\max(\|h\|_2,\|g\|_2)\le1/25\). Both arguments
inside \(C,C^*\) have norm less than \(1/9\). Thus
\(\|C-1\|_2\le6\sum_{j\ge2}9^{-j}=1/12\) after substitution. Each
logarithm has norm below \(0.09\) and its derivative in \(h\) or \(g\)
has norm at most \(6\sum_{j\ge2} j9^{-j}/(1-1/12)<0.21\). This proves
contraction into the ball. Uniform iteration gives a unique holomorphic
solution there, with \(\|h\|_2,\|g\|_2<0.026\).

Let \(L=7h+T_+=-7g-T_-\) and \(U=1+zL'/7\), where the prime denotes
differentiation in the circle variable. The functions \[
B(z)=z^7e^{L(z)},\quad
\widetilde B(z^{-1})=z^{-7}e^{-L(z)},\quad
O(z)=\exp(2P_+\log U),\quad
\widetilde O(z^{-1})=\exp(2P_-\log U) \tag{6}
\] are analytic disk functions in their respective displayed arguments.
In fact \(B=p_t(ze^h)\) and the second function has the
conjugate-coefficient polynomial expression with \(s,g\). The apparent
singularities at the origin cancel. For the logarithm, \(\|L\|_2<0.28\)
and \[
\|U-1\|_{\sqrt2}\le 2\|L\|_2/7<0.08,
\qquad
\|\log O\|_{\sqrt2},\|\log\widetilde O\|_{\sqrt2}<0.18,
\] using \(\sup_{j\ge1} j2^{-j/2}<2\).

For \(s=\overline t\) the two halves of (5) are reflected conjugates, by
uniqueness. On \(T\) the function \(L\) is imaginary and \(B\) has
modulus one and winding number seven. The map \(z\mapsto ze^h\) is
univalent on the closed disk since \(\|h\|_2<0.026\) gives
\(\sup_D |zh'|<0.026\) and its derivative has positive real part. Hence
\(B\) maps the disk properly with degree seven. Its six critical points
counted with multiplicity exhaust those of \(p_t\) because the change of
variable is injective and has nonzero derivative. The count follows from
the argument principle for \(zB'/B>0\) on \(T\). Consequently the cover
has precisely the stated type for \(t>0\). On \(T\) one has
\(U=zB'/(7B)=|B'|/7\), so \(O=O_B\), and the tilded disk functions have
conjugate Taylor coefficients to their counterparts.

For \(|a|\le1/100\) these bounds give embeddings with positive curvature
throughout the indicated range of real \(t\). Indeed \(|\arg O|<0.18\),
\(|\arg(1-\overline a B)|\le-\log(1-|a|)\) on the disk, and the
derivative \(F'=O\phi_a'(B)\) has positive real part. Integrating on
segments proves injectivity. On \(T\), \[
\left|z\frac{F''}{F'}\right|
\le 2(0.18)+\frac{2|a|\,7(1+0.08)}{1-|a|}<1.
\] Positivity of \(\operatorname{Re}(1+z F''/F')\) gives strict
positivity of the signed curvature. All functions extend across \(T\)
and the primitives converge smoothly to the identity as \(t,a\to0\).

For nonnegative integers \(m,n\) put \[
M_{mn}(t,s)=\frac1\pi\int_D
O(z)\widetilde O(\overline z) B(z)^m\widetilde B(\overline z)^n\,dA(z).
\] These moments are holomorphic in the two parameters, with \[
|M_{mn}|\le \exp(0.36+0.28(m+n)). \tag{7}
\] Rotating \(t\) by \(e^{i\theta}\) and \(s\) by \(e^{-i\theta}\) while
rotating \(z\) by \(e^{i\theta}\) leaves (5) unchanged. Thus the Taylor
coefficients \([t^i s^j]M_{mn}\) vanish unless \[
i-j=7(m-n). \tag{8}
\] Moreover there are no terms with \(i=1\) or \(j=1\). This follows by
iteration in (5) from \(c_1=0\), and is preserved by every operation in
(6). This extra cancellation is important for the remainder in (1).

\section{The first off-diagonal
moments}\label{the-first-off-diagonal-moments}

Write \(M_{mn}(t)=M_{mn}(t,t)\) for real \(t\). The key formula, for
every integer \(n\ge0\), is \[
\operatorname{Im} M_{n+1,n}(t)=\kappa_n t^7+O_n(t^{11}),\qquad
\kappa_n=\frac{7\sqrt7(3n+2)}
{8(7n+3)(7n+4)(7n+5)(7n+6)(7n+8)}. \tag{9}
\] In particular \textbf{every} coefficient has the same sign. By (8)
the only term to compute is \([t^7]M_{n+1,n}(t,0)\). At \(s=0\) the
solution of (5) has \(h=0\), \(g=-\log C(t/z)/7\). Put \[
D_C(q)=1-\frac{qC'(q)}{7C(q)} .
\] Then \(B(z)=z^7 C(t/z)\), \(O(z)=1\),
\(\widetilde B(\zeta)=\zeta^7/C(t\zeta)\) and
\(\widetilde O(\zeta)=D_C(t\zeta)^2\). Integrating the monomials in
\(z,\overline z\) gives the desired complex coefficient \[
\sum_{j=0}^7
\frac{[q^{7-j}]C(q)^{n+1}\ [q^j]\{D_C(q)^2 C(q)^{-n}\}}{7n+j+1}. \tag{10}
\] Here each square-bracket coefficient operator acts on just the factor
following it. Indeed the surviving disk integrals have equal exponents
\(7n+j\) in the two variables.

For a reproducible reduction of (10), use \(C_j\) in place of \(c_j\)
and divide each product of coefficients by \(-c\), since their degrees
total seven. Reduce using \(\alpha^2=(7\alpha-7)/2\). The coefficient of
\(\alpha\) in each resulting numerator, multiplied by \(96/7\), is
listed below. Put \(x=7n\). \[
\begin{array}{c|l}
j & (96/7)\text{ times the coefficient of }\alpha\\ \hline
0 &(n+1)(x+1)(x+2)\\
1 &0\\
2 &-2(n+1)(x+2)(x+4)\\
3 &-(n+1)(x+6)^2\\
4 &(n+1)(x^2+9x+16)\\
5 &2(n+1)(x^2+15x+62)\\
6 &0\\
7 &-(49n^3+175n^2+216n+92)
\end{array}
\] For instance the table can be obtained by setting \(d_0=e_0(p)=1\)
and, for \(1\le i\le7\), using \[
\begin{aligned}
d_i&=(1-i/7)C_i-\sum_{j=1}^i C_j d_{i-j},\\
e_i(p)&=\frac1i\sum_{j=1}^i ((p+1)j-i) C_j e_{i-j}(p).
\end{aligned}
\] These are the coefficients of \(D_C\) and \(C^p\) before scaling by
\(\gamma^{-i}\). Multiply \(e_{7-j}(n+1)\) by
\(\sum_{l+r+s=j}d_l d_r e_s(-n)\) and divide by \(-c\). Dividing the
table entries by \(x+j+1\) and summing gives
\(48(3n+2)/\prod_{j\in\{3,4,5,6,8\}}(x+j)\). Since
\(\operatorname{Im}\alpha=\sqrt7/4\), formula (9) follows. At \(n=0\)
the full coefficient in (10) is \((5497+7i\sqrt7)/11520\).

\section{The signed area and the boundary of parameter
space}\label{the-signed-area-and-the-boundary-of-parameter-space}

Expand the kernel in (4) as the product of the two geometric
derivatives. As \(M_{nm}=\overline{M_{mn}}\) on real \(t\), the
normalized difference satisfies \[
\begin{aligned}
\frac{A_+(b,a)-A_-(b,a)}{\pi(1-|a|^2)^2}
&=4\sum_{n\ge0,\ k\ge1}(n+1)(n+k+1)|a|^{2n}\\
&\hspace{13mm}{}\times\operatorname{Im}(a^k)\operatorname{Im} M_{n+k,n}(t).
\end{aligned} \tag{11}
\] The quotient \(\operatorname{Im}(a^k)/\operatorname{Im}a\) extends
polynomially and has modulus at most \(k|a|^{k-1}\). On any
\(|a|\le r<1\), divide (11) by \(\operatorname{Im}a\) with this
convention. The series is holomorphic in complex \(t\) near zero after
replacing each imaginary moment by
\((M_{n+k,n}(t,t)-M_{n,n+k}(t,t))/(2i)\). Indeed, by (6) the two disk
functions \(B,\widetilde B\) have sup norms tending to one as \(t\to0\),
so the series converges normally if the radius is small enough for \(r\)
times those norms to be less than one. By (8)--(9) and Cauchy's estimate
we have uniformly on the compact subdisk \[
\begin{aligned}
\frac{A_+(b,a)-A_-(b,a)}{\pi}
&=(1-|a|^2)^2 b\operatorname{Im}a\left[\mathcal K(|a|^2)+O_r(b^{4/7})\right],\\
\mathcal K(q)&=4\sum_{n\ge0}(n+1)(n+2)\kappa_n q^n\ge8\kappa_0=K
\qquad (0\le q<1).
\end{aligned}\tag{12}
\] The terms with \(k\ge2\) begin at degree at least fourteen, and the
next admissible degree for \(k=1\) is eleven.

For an elementary explicit range take \(|a|\le1/100\). On
\(|t|\le1/20\), (7) bounds the analytic series after division by
\(\operatorname{Im}a\) by \[
16\sum_{n\ge0}(n+1)^2(1/2500)^n
\sum_{k\ge1}k(k+1)(1/50)^{k-1}<100.
\] Here we used \(e^{0.36+0.28(m+n)}<2^{m+n+1}\) and
\(n+k+1\le(n+1)(k+1)\). The remainder after degree seven is bounded by
\(200(20t)^{11}\) for \(0<t\le1/40\). Consequently for
\(0<b\le10^{-35}\), \[
\frac{|A_+-A_-|}{\pi}\ge
\frac{(1-|a|^2)^2}{100}\,b|\operatorname{Im}a|. \tag{13}
\] Indeed \(t\le10^{-5}\) makes \(200\times20^{11}t^4<0.001\), while
\(K>0.012\).

We next show that a single compact subdisk suffices for \textbf{all
embeddings} as \(b\to0\). If embeddings existed with \(b\to0\) and
\(|a|\to1\), pass to a subsequence with \(a\to a_0\in T\). Divide the
primitive by \(1-|a|^2\) and remove the irrelevant constant phase. Its
derivative converges locally uniformly to
\((1-\overline a_0 z^7)^{-2}\). A nonconstant locally uniform limit of
univalent functions is univalent by Hurwitz's theorem. Rotations
therefore imply univalence of \[
H(z)=\int_0^z \frac{dw}{(1-w^7)^2}
=\frac{z}{7(1-z^7)}+\frac67\int_0^z\frac{dw}{1-w^7}.
\] This is impossible. Along \(z=1-\delta e^{-i\theta}\) with
\(\pi/7<\theta<\pi/2\) and \(\delta\downarrow0\) we have
\(0<\arg z<\pi/7\) and \(H(z)\sim e^{i\theta}/(49\delta)\), since the
integral has at most logarithmic growth. Thus
\(\operatorname{Im}(e^{-i\pi/7}H(z))>0\). It is negative at small
positive multiples of the same \(z\). At an intermediate point \(w\) the
value lies on the line \(e^{i\pi/7}\mathbb R\). The distinct point
\(e^{2\pi i/7}\overline w\) has the same value by the real coefficients
and rotational symmetry. This contradiction proves the compactness
assertion.

For the ordered values \(u,v\) of §2, one has \[
b\operatorname{Im}a=\operatorname{Im}\big(\overline u\phi_u(v)\big)
=\frac{(1-|u|^2)\operatorname{Im}(\overline u v)}{|1-\overline u v|^2}.
\] Together with (12), \(|a|=|u|\) and \(b\sim |v-u|\) at zero, this
proves (1) and the sign assertion. In particular (2) follows from the
actual choice of \(u,v\) in {[}HST{]}. Equivalence of covers and
uniqueness of the realization in §2 identify the unordered pair without
a choice of point versus line label. As another example, at the real
reference values \(0,b\) and common disk parameter \(a=ib\) the gap is
\(\pi K b^2(1+O(b^{4/7}))\). At \(a=0\) the images are mirror congruent.

\section{The optimal isoperimetric
scale}\label{the-optimal-isoperimetric-scale}

First we justify using the small-parameter expansion along
\textbf{every} sequence for which \(\mathcal D\to0\). Each area is at
most \(\pi\) by the isoperimetric inequality, so each tends to \(\pi\).
Take one image and parametrize its boundary positively by arclength
\(s\in[0,2\pi]\). Write its Fourier series as \(\sum_j d_j e^{ijs}\).
Parseval's identity for the derivative and the area formula for a Jordan
curve give \[
\sum_j j^2|d_j|^2=1,\qquad
\sum_j j|d_j|^2=A/\pi.
\] Thus \(\sum_{j\ne0,1} j^2|d_j|^2\to0\). Cauchy--Schwarz shows uniform
convergence, after translation and rotation, to the unit-speed unit
circle, since \(|d_1|\to1\). By winding number the image contains a
concentric disk of radius \(1-o(1)\) and lies in one of radius
\(1+o(1)\).

Precompose its conformal map \(F\) by a source automorphism to send zero
to the common center. Adjust phase so \(F'(0)>0\). Schwarz's lemma for
the map and its inverse gives \(F'(0)\to1\). For the corresponding
precomposed cover, now with actual branch values \(u,v\), write
\(\rho=|F'|=|B'|/7\) on \(T\) and denote angular averages by brackets.
Then \(\langle\rho\rangle=1\) and
\(\langle\log\rho\rangle=\log F'(0)\to0\). By Jensen's inequality
\(\langle\sqrt\rho\rangle\to1\). Thus \(\sqrt\rho\to1\) in \(L^2\) and
\(\rho\to1\) in \(L^1\). Integration of the angular derivative \(7\rho\)
of the argument of \(B\) proves uniform convergence on \(T\) to \(z^7\)
up to a target rotation. The maximum principle gives convergence on
\(\overline D\). By Rouché's theorem all six critical points tend to
zero, so both critical values tend to zero in modulus. This proves the
required reduction.

For real \(t=b^{1/7}\), expansion of (5) gives \[
L=c_2 t^2 z^{-2}-\overline{c_2} t^2 z^2+O(t^3).
\] It follows from (6) that, with an irrelevant phase removed, the plus
derivative is \(F'=1+W+R\) where \[
W=-\frac47\overline{c_2}t^2 z^2+2\overline a z^7,
\qquad \|R\|_\infty=o(t^2+|a|).
\] For the minus derivative replace \(c_2\) by its conjugate. Write
\(q=t^2+|a|\). Expanding the exact perimeter condition
\(\langle |F'|\rangle=1\) gives \[
\operatorname{Re}R(0)=-\frac12\langle(\operatorname{Im} W)^2\rangle+o(q^2)
=-\frac14\langle |W|^2\rangle+o(q^2),
\] because \(W\) and \(W^2\) have zero average. Integrating \(|F'|^2\)
instead over the disk, the coefficient \(W_j\) contributes
\(|W_j|^2/(j+1)\) to the normalized quadratic term. Hence for either
sign \[
1-\frac{A_\pm}{\pi}
=\left(\frac12-\frac13\right)\frac{16}{49}|c_2|^2 t^4
+\left(\frac12-\frac18\right)4|a|^2+o(q^2)
=C_* t^4+\frac32 |a|^2+o(q^2). \tag{14}
\] Together with (12), this bounds the ratio in (3) by \[
(K+o(1))\frac{\lambda}{(C_*+3\lambda^2/2)^{9/4}},
\qquad \lambda=|a|/t^2,
\] with uniform relative control of the denominator even when
\(\lambda\) is unbounded. Differentiation gives the unique maximum at
\(\lambda=\lambda_*\). Choose \(b=t^7\) and \(a=i\lambda_* t^2\) in (4).
The resulting strictly convex pairs attain the limit and prove Theorem
B.

\section{A finite certificate for the original Hu--Shi--Tang
ray}\label{a-finite-certificate-for-the-original-hushitang-ray}

This section is independent of the asymptotic proofs above. It gives an
explicit range for a two-sided estimate on the original ray, and
computes the next nonzero term. For each choice of
\(\alpha=(7\pm i\sqrt7)/4\), take the corresponding \(P,c,C_j\) before
the scaling by \(\gamma\). Let \[
Q(X)=\sum_{j=0}^7 C_j X^j-\frac c{1+i} X^7,
\qquad
r^7=-\frac{(1+i)\epsilon}{c},\qquad \chi=|r|.
\] Then \[
z^7 Q(r/z)=\epsilon+(1+i)\epsilon\left(1-\frac{P(z/r+\alpha/7)}c\right).
\] Both choices give the same \(\chi\) because \(|c|^2=2985984/823543\).
The desired unordered pair is realized by these two polynomials. Indeed
affine changes in the source and the common affine change of the target
preserve the distinct plane covering classes. To see this directly, use
the inverse image of the segment joining the two finite branch values.
Its cyclically ordered bipartite tree is the one in §2, since
continuation around each endpoint orders the incident lifts. Before the
common target change the polynomials are conjugate after conjugating the
source, and reflection reverses the distinguished cyclic order. The
segment and its two meridians lie inside the target disk after the
change, so the two disk classes remain distinct. We take the difference
in order of the two signs of \(\alpha\) in this section.

Use (5)--(6) with \(Q\) replacing \(C\) and independent \(r,s\)
replacing \(t,s\). Rotational covariance (8) with \(m=n=0\) makes each
normalized area a series in \(rs\), hence in \(\chi^2\) on the real
slice \(s=\overline r\). The two sign choices can therefore be compared
at the same positive real \(r=\chi\), even though the original seventh
roots have different phases. Write \(\sum_{j\ge0} D_j\chi^{2j}\) for the
difference divided by \(\pi\).

\textbf{Analytic bounds.} Absolute values of coefficients of \(Q\) of
degrees two through seven are bounded respectively by \[
4.25,\quad1.1,\quad6.5,\quad2.2,\quad3,\quad2 .
\] For \(|r|,|s|\le1/5\), use (5) with norm radius \(1.2\) and ball
radius \(0.16\). The substituted argument has norm below \(0.282\). With
the displayed coefficient bounds, the norm of \(Q-1\) after substitution
is below \(0.41\), that of \(\log Q\) below \(0.53\), and the derivative
of this logarithm in the unknown below \(1.61\). The last estimate uses
\(\sum_{j=2}^7 j|Q_j|\,0.282^j/(1-0.41)\), where \(Q_j\) denotes the
coefficient of degree \(j\). Thus (5) contracts the ball into itself. We
have \(\|L\|_{1.2}\le1.65\), and \(\|U-1\|_1\le2.01(1.65)/7<1/2\) since
\(\sup_{j\ge1} j/1.2^j<2.01\). The two outer functions have norm at most
four at radius one. Cauchy's estimate in the two variables gives \[
|D_j|\le32\times5^{2j}. \tag{15}
\] For actual \(\chi\le1/10\) the maps are embeddings of positive
curvature. Indeed use radius \(1.6\) and ball radius \(0.05\) in (5).
The argument norm is below \(0.169\), \(\|\log Q\|_{1.6}<0.143\), its
derivative in the unknown has norm below \(0.33\), and
\(\|L\|_{1.6}<0.5\). Thus \(\|U-1\|_{1.25}<0.11\) by
\(\sup_{j\ge1} j(1.25/1.6)^j<1.5\). Consequently
\(\|\log O\|_{1.25}<0.24\) and \(\sup_T |zO'/O|<0.4\) since
\(\sup_{j\ge1}j/1.25^j<1.64\). The same segment and curvature arguments
as in §4 apply. The map \(ze^h\) is univalent by the bounds on \(h,zh'\)
as in that section, giving the proper covers. The solution for this
smaller parameter range agrees with the preceding one by uniqueness of
the contraction on the larger ball.

\textbf{Exact calculation.} The companion file \texttt{stek\_cert.py}
uses only standard Python integer and rational arithmetic. The following
recurrences specify the calculation independently. In (5) put \(X=r/z\),
\(Y=sz\). A coefficient of \(X^iY^j\) has circle frequency \(j-i\), so
\(P_+\) retains \(i<j\) and half of \(i=j\). Work modulo
\((X^{35},Y^{35})\). Set \[
T=\sum_{k=2}^{34} [w^k]\log Q(w)\ X^k e^{-kh},
\qquad h=-P_+(T+T^*)/7,
\] where \(T^*\) interchanges \(X,Y\) and conjugates coefficients. The
expression \([w^k]\log Q(w)\) is taken before multiplying by
\(X^k e^{-kh}\). Each coefficient of \(T\) depends only on lower total
degrees of \(h\). Next form \[
U=1+\frac17(Y\partial_Y-X\partial_X)(7h+T),
\qquad O=\exp(2P_+\log U).
\] Let \(o_{ij}\) be its ordinary coefficients. The normalized area
coefficient of order \(l\) in \(rs\) is \[
\sum_{0\le i\le j\le l}
\frac{o_{ij}\overline{o_{l-j,l-i}}}{j-i+1}.
\] This is the integral of the products of the matching disk monomials.
In the code the stored coefficients are multiplied by
\(14^{i+j}(i+j)!\). For \(G=\exp F\) with \(F(0,0)=0\), applying
\(X\partial_X+Y\partial_Y\) gives the recurrence for the scaled
coefficients \[
\widehat G_{ij}
=\sum_{0<p+q\le i+j}\binom{i+j-1}{p+q-1}
\widehat F_{pq}\widehat G_{i-p,j-q}\qquad(i+j>0),
\] where negative indices are omitted. Solving for \(\widehat F_{ij}\)
gives the logarithm recurrence. Coefficients are handled in the basis
\(1,i,\sqrt7,i\sqrt7\). All integer divisions are checked for exactness.

The resulting finite identities and bound are \[
\begin{aligned}
&D_0=\cdots=D_6=D_8=0,\qquad
D_7=\frac{5184\sqrt7}{588245},\qquad
D_9=-\frac{594}{49}D_7,\\
&\sum_{j=8}^{34}|D_j|\,10^{14-2j}<11\sqrt7\times10^{-6}.
\end{aligned}
\] By (15), for \(0<\chi\le0.1\) the remaining tail divided by
\(\chi^{14}\) is bounded by \[
\frac{32(5\chi)^{70}}{(1-25\chi^2)\chi^{14}}<4\times10^{-6}.
\] Since \(D_7\chi^{14}=K\epsilon^2\) and \(\chi^7=\sqrt2\epsilon/|c|\),
these estimates give the more precise expansion and the promised uniform
inequality \[
\begin{aligned}
\frac{\big|\,|\Omega_{P,\epsilon}|-|\Omega_{L,\epsilon}|\,\big|}{\pi K\epsilon^2}
&=1-\frac{594}{49}\left(\frac{\sqrt2\epsilon}{|c|}\right)^{4/7}+O(\epsilon^{6/7}),\\
\left|\frac{\big|\,|\Omega_{P,\epsilon}|-|\Omega_{L,\epsilon}|\,\big|}{\pi K\epsilon^2}-1\right|
&<\frac1{500}\qquad(0<\epsilon\le10^{-7}).
\end{aligned}
\] The exponent \(4/7\) in the relative error of (2) is therefore
attained.

\section*{Reference and scope}\label{reference-and-scope}
\addcontentsline{toc}{section}{Reference and scope}

{[}HST{]} Tao Hu, Jiachen Shi and Quanyu Tang,
\href{https://arxiv.org/pdf/2608.10557v2}{Strictly Convex
Steklov-Isospectral Plane Domains, arXiv:2608.10557v2, 15 August 2026}.
Theorem 1.1.2 states the geometric and spectral result. Proposition
2.3.1 realizes the boundary modulus. Lemma 3.1.1 and §3.2, (1)--(2)
specify the actions, polynomials and branch values. Proposition 3.3.1
and (3)--(4) produce the weighted spectra. The normalization following
(11) divides lengths by seven.

The arithmetic verification in §8 concerns only that specific ray. The
sign theorem for small pseudohyperbolic distance does not address
arbitrary widely separated branch values. The optimal deficit exponent
in Theorem B does not give a universal estimate on all
Steklov-isospectral planar domains. The point-versus-line naming of the
larger area depends on identifying the chosen orientation of the
order-seven permutation, so the comparison with {[}HST{]} is stated in
absolute value.

The companion reproducibility archive contains
\texttt{moments\_check.py} (symbolic verification; SymPy required) and
\texttt{stek\_cert.py} (exact arithmetic; Python standard library only).

AI tools used: ChatGPT

\end{document}